\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=151mm,textheight=230mm,centering,headsep=7mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\den}{\operatorname{den}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ind}{\mathbf{1}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={Prescribed prime powers missed by first-order parity observations of rational Collatz cycles},pdfauthor={MoZiling8},pdfsubject={Research preprint},pdflang={en}}
\title[Prescribed primes missed by parity observations]{Prescribed prime powers missed by first-order\\ parity observations of rational Collatz cycles}
\author{\NoCaseChange{MoZiling8}}
\date{December 28, 2026. Research preprint}
\begin{document}
\begin{abstract}
For a positive rational cycle of the shortcut Collatz map, take the
sum of its entries and all sums selected by one cyclic shift of its
parity word. Write $Q$ for the cycle denominator and $Q_1$ for the least
common denominator of these readings. Given any finite set of primes
$p\ge5$ and arbitrary positive thresholds $a_p$, we construct primitive
cycles with $v_p(Q)\ge a_p$ and $v_p(Q_1)=0$ simultaneously for every
prescribed prime, while $Q_1$ tends to infinity. A second construction
makes the full power $5^e$ disappear for any prescribed $e$, with 5
coprime to the period, weight and common reduction factor. The proofs
combine adjacent interchanges of bits with projective difference sets
and a prime-power estimate for a product of two trace indicators.
\end{abstract}
\maketitle

\section{What a single tag can miss}

For a positive rational with odd denominator, define its parity by
its reduced numerator. The shortcut Collatz map takes $x$ to $x/2$
at even inputs and to $(3x+1)/2$ at odd inputs. On a cycle
$(x_i)_{i\in\Z/n\Z}$ of least period $n$, write $s_i$ for this parity.
We consider the readings
\[
  R=\sum_i x_i,\qquad R_t=\sum_i x_i s_{i+t}\quad(0\le t<n).
\]
All sums take one lap. Let $Q$ be the common reduced denominator of
the entries, $Q_0=\den R$ and $Q_1$ the least common denominator of
$R$ and all $R_t$. Then $Q_0\mid Q_1\mid Q$. We say a prime $p\mid Q$
is \emph{missed} if $p\nmid Q_1$. In that case the entire $p$-part of
$Q$ has disappeared.

Problem FC6 of \cite{FC} asks whether $Q>1$ forces $Q_1>1$.
Its examples include a cycle of period 465 with $Q_1=Q/5>1$.
The elementary distinction between detecting a nonintegral cycle and
recovering every denominator factor is thus already present in the
question. We address the extent to which the missed primes can be
chosen in advance.

\begin{theorem}\label{th:many}
For any finite nonempty set $\mathcal P$ of primes at least 5 and
integers $a_p\ge1$, there is a sequence of positive rational cycles
of least periods tending to infinity such that
\[
 v_p(Q)\ge a_p,\qquad v_p(Q_1)=0\quad(p\in\mathcal P),\qquad
 Q_0\longrightarrow\infty .
\]
The weight of the parity word can be held fixed along the sequence.
\end{theorem}

The lower thresholds are arbitrary. The theorem does not prescribe
the exact valuation at each prime. In the construction each prescribed
prime also divides the period and the factor canceled from the initial
cycle fraction. The next result separates these phenomena.

Given a binary word of period $n$ and weight $K$, write
$D=2^n-3^K$. On a positive cycle $D>0$ and we call $g=D/Q$ the
common reduction factor. We verify these assertions below.

\begin{theorem}\label{th:one}
For every $e\ge1$ there is a sequence as in Theorem~\ref{th:many}
with
\[
 5\nmid nKg,\qquad v_5(Q)=e,\qquad v_5(Q_1)=0 .
\]
For every prime $p\ge5$ and every $a\ge1$ there are also sequences
with $p\nmid g$, $v_p(Q)\ge a$, $v_p(Q_1)=0$ and $Q_0\to\infty$.
In this last assertion we impose no coprimality on $nK$.
\end{theorem}

Neither theorem produces $Q_1=1$. The parameterization of rational
cycles belongs to the classical theory \cite{Lag}. The shift-rank
criterion in \cite{Rank} restricts a missed prime. The earlier work
\cite{Prior} bounds $Q_1$ on families described by at most five
repeated blocks. Here the choice of local factors is the main issue.
Our selectors use classical Singer difference sets \cite{Singer,MX}.
The connection between character valuations and base-$p$ digits is
also classical \cite[Section 3]{EHKX}. We give the particular estimate
for two translated indicators directly.

\section{Blocks and the part seen by the total}

\subsection{Two weight sequences}
Fix a primitive binary word of length $n$ with $K>0$ and $D>0$.
Let $P_i=\sum_{0\le j<i}s_j$ for $0\le i\le n$, and set
\[
 F_i=\sum_{j=0}^{n-1}s_{i+j}2^j3^{\sum_{j<t<n}s_{i+t}},
 \qquad u_i=3^{P_i}2^{-i},\qquad v_i=u_i^{-1}.
\]
The identity $2F_{i+1}=3^{s_i}F_i+Ds_i$ follows by changing the
starting bit. Since $F_i\equiv s_i\bmod2$ and $(D,6)=1$, the entries
$x_i=F_i/D$ have the required parities, form a positive cycle, and
have common denominator $Q=D/\gcd(D,F_0)$. Primitivity gives least
period $n$. Conversely, composing the affine branches round a cycle
gives $Dx_i=F_i$, hence $D>0$ and the same formulas. A repeated parity
word would give a shorter cycle by uniqueness of the affine fixed
point.

Put $U=\sum_{i<n}u_i$, $V=\sum_{i<n}v_i$ and
$W_t=\sum_{i<n}u_i s_{i+t}$. All rational congruences use denominators
prime to the modulus. For every divisor of $D$, powers of 2 and 3
are units. We have
\begin{equation}\label{eq:reduction}
 g=\gcd(D,V),\qquad Q_0=\frac{D}{\gcd(D,VU)},\qquad
 Q_1=\frac{Q}{\gcd(Q,U,W_0,\ldots,W_{n-1})}.
\end{equation}
Indeed $v_{i+1}-v_i=(1-4s_i/3)v_i$, $v_n\equiv1\bmod D$ and
$F_0=3^{K-1}\sum s_iv_i$. This gives $4F_0\equiv3^K V\bmod D$.
Modulo $Q$ the values $F_i/g$ are $u_i$ times the unit $F_0/g$,
which proves the last formula. Taking just the total gives
$Q_0=Q/\gcd(Q,U)$, equivalent to the middle expression by valuations.

\subsection{One adjacent interchange}
Take two blocks $x,y$ of length $m$, weight $k$, differing by a
single interchange of $01$ and $10$. Put $a=2^m$, $c=3^k$, $a>c$,
$r=c/a$. A nonconstant primitive selector $b$ of length $N$ chooses
$x$ for zero and $y$ for one. Then $n=mN$, $K=kN$, $D=a^N-c^N$.
The two bit positions that vary between blocks are adjacent modulo
$m$. A period must stabilize this pair since it maps constant residue
classes to constant ones. For $m>2$ it is a multiple of $m$ and
primitivity follows from that of $b$. For $m=2$ an odd period would
make all consecutive pairs complementary and the selector constant.

Write $u_i^x,v_i^x$ for the within-block weights starting from 1.
For $0\le i<m$ we have
\begin{equation}\label{eq:block}
 u_{jm+i}=r^j(u_i^x+b_j\delta_i),\qquad
 v_{jm+i}=r^{-j}(v_i^x+b_j\epsilon_i).
\end{equation}
Only the second position of the interchange has nonzero
$\delta_i=u_i^y-u_i^x$ and $\epsilon_i=v_i^y-v_i^x$.
Both nonzero differences are signed products of powers of 2 and 3.
These statements follow from the change by one in the prefix weight.

\begin{lemma}\label{lem:transfer}
Let $d\mid D$. If
\[
 \sum_{j<N}r^j,\qquad \sum_{j<N} b_j r^j,\qquad
 \sum_{j<N} b_j b_{j+t} r^j\quad(0\le t<N)
\]
all vanish modulo $d$, then $U$ and every $W_t$ vanish modulo $d$.
\end{lemma}
\begin{proof}
For fixed $i$ a shifted bit at position $jm+i+t$ is an affine
function of $b_{j+\lfloor(i+t)/m\rfloor}$. Multiplying by the first
weight in \eqref{eq:block} gives the three types above and the sum
of a shifted selector against $r^j$. The latter is a unit multiple
of the unshifted sum since $r^N\equiv1\bmod d$.
\end{proof}

\begin{lemma}\label{lem:escape}
For every fixed selector $b$ as above, $Q_0\to\infty$ as
$a-c\to\infty$. In particular $a-c>N^2$ suffices for $Q_0>1$.
\end{lemma}
\begin{proof}
Let $C(X)=\sum_{j<N}b_jX^j$. Some $N$th root $\zeta\ne1$ has
$C(\zeta)\ne0$, since the selector is nonconstant. Take $d$ to be
its order and $f=\varphi(d)$. Put
\[
 H=a^f\Phi_d(c/a),\qquad
 P(X)=C(X)X^{N-1}C(X^{-1}).
\]
The integer $H$ divides $D$ and $H\ge(a-c)^f$ by the product over
primitive roots. Modulo $H$ we have $\Phi_d(r)=0$, so both geometric
sums $\sum r^{\pm j}$ vanish, by polynomial divisibility. Now
\eqref{eq:block} makes $VU$ a unit multiple of $P(r)$ modulo $H$.
Consequently $\gcd(H,VU)$ divides the integer resultant
$\Res(\Phi_d,P)$ by its polynomial B\'ezout identity. Every primitive
$d$th root is conjugate to $\zeta$, so this resultant is nonzero and
its absolute value is at most $N^{2f}$. By \eqref{eq:reduction},
\[
 Q_0\ \ge\ H/\gcd(H,VU)\ \ge\ ((a-c)/N^2)^f .
\]
The first inequality follows prime by prime, even when $H$ and
$D/H$ have common factors.
\end{proof}

\section{A simultaneous construction}

We first prescribe the primes, allowing them to divide the common
reduction factor. The following selector separates the valuation of
the period from that of the count of ones.

\begin{lemma}\label{lem:singer}
Let $p\ge5$ be prime, $e\ge1$ and $d\ge e+2$. Write
$J=(p^d-1)/(p-1)$. There is a primitive selector $b$ of length
$N_p=p^e J$ satisfying
\begin{equation}\label{eq:selector}
 p^{e+1}\mid\sum b_j,\qquad p^e\mid\sum b_j b_{j+t}\quad
 \text{for every }t,\qquad p\mid\sum j b_j .
\end{equation}
\end{lemma}
\begin{proof}
Take a generator $\theta$ of $\F_{p^d}^{\,*}$ and a nonzero
$\F_p$-linear form $\lambda$ on the field. Set
$z_i=\ind_{\lambda(\theta^i)\ne0}$ on $\Z/J\Z$.
This is the complement of a Singer hyperplane. Indeed $\theta^J$
generates the scalars, and the first $J$ powers represent the lines.
For $t\ne0\bmod J$ the forms $\lambda(X)$ and
$\lambda(\theta^t X)$ are independent. Proportionality with ratio
$\beta$ would make $\lambda((\theta^t-\beta)X)$ identically zero
although the multiplier is invertible. Thus, counting nonzero
values on vectors and dividing by $p-1$,
\[
 \sum_i z_i=p^{d-1},\qquad
 \sum_i z_i z_{i+t}=(p-1)p^{d-2}\quad(J\nmid t).
\]
In particular $z$ has period exactly $J$.

Write $\eta(j)=\ind_{p^e\mid j}$ and set
$b_j=z_{j+\eta(j)}$. In a fixed layer $j\bmod p^e$, the coordinate
$j\bmod J$ takes every value. Each layer gives $p^{d-1}$ ones
and contributes one of the two counts above to any given correlation.
Uniformity of the layer sizes also gives the last claim of
\eqref{eq:selector}. If $t$ is a period, each layer gives
$J\mid t+\eta(j+t)-\eta(j)$. A layer with both indicators zero
exists, so $J\mid t$. Then $\eta(j+t)=\eta(j)$ in every layer,
whence $p^e\mid t$ as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:many}]
Set $k=\lcm_{p\in\mathcal P}\big(p^{a_p-1}(p-1)\big)$ and initially take
$m=2k$. Then $e_p=v_p(2^m-3^k)\ge a_p$, by Euler's theorem.
Keep $k$ fixed and increase $m$ by multiples of
$\lcm_{p\in\mathcal P}\big(p^{e_p}(p-1)\big)$. This preserves $2^m$ modulo
$p^{e_p+1}$ and hence preserves every $e_p$. We use
\[
 x=1^{k-1}01\,0^{m-k-1},\qquad y=1^k0^{m-k}.
\]
The inverse weight sum $V_y$ in one block vanishes modulo each
$p\in\mathcal P$. The first $k$ weights have ratio $2/3$ and
the remaining $m-k$ have ratio 2. Both lengths are multiples of
$p-1$, and neither ratio is 1 modulo $p$. Only the weight at
index $k$ changes in $x$, by $2v_k^y$, so $p\nmid V_x$.

For each $p$ choose $d_p\ge e_p+2$ so that the resulting $J_p$
are pairwise coprime and avoid every prime in $\mathcal P$.
At each step take $d_p$ prime and larger than every prime to be
avoided, including factors of the previous $J$'s. For an avoided
prime $l$, if $l=p$ then $J_p\equiv1\bmod l$. If $p\equiv1\bmod l$,
then $J_p\equiv d_p\not\equiv0\bmod l$. In the remaining case
$l\mid J_p$ would force $\ord_l(p)=d_p>l-1$.

Take the selectors of Lemma~\ref{lem:singer} and set
\[
 N=\prod_{p\in\mathcal P}N_p,\qquad
 b_j=\prod_{p\in\mathcal P} b^{(p)}_{j\bmod N_p}.
\]
The moduli are coprime. The support is a nonempty Cartesian product,
so a translation preserving it must preserve every projection.
Thus $b$ is primitive. Weights and correlations multiply, and counts
of ones are uniform modulo each $p$. Hence \eqref{eq:selector} holds
for $b$ at $p$ with $e=e_p$, and $v_p(N)=e$.

Fix $p$ and $e$ as above. The elementary lifting identity
\[
 v_p(a^N-c^N)=v_p(a-c)+v_p(N)=2e
\]
follows by factoring a coprime-to-$p$ power as a geometric sum and
expanding each successive $p$th power by the binomial theorem.
Since $r\equiv1\bmod p^e$, Lemma~\ref{lem:transfer} shows that $U$
and every $W_t$ vanish modulo $p^e$. For the denominator we need
one more digit. Putting $\Delta=r^{-1}-1$, we have
\begin{align*}
 V&=\sum_{j<N}r^{-j}\big(V_x+b_j(V_y-V_x)\big)\\
  &\equiv \sum_{j<N}(1+j\Delta)\big(V_x+b_j(V_y-V_x)\big)
      \equiv N V_x\pmod{p^{e+1}} .
\end{align*}
Here $2e\ge e+1$, $p\mid N(N-1)/2$, and we used both moment
conditions in \eqref{eq:selector}. It follows that $v_p(g)=e$
and $v_p(Q)=e$. Equation~\eqref{eq:reduction} now gives
$v_p(Q_1)=0$. The selector is fixed along the progression of $m$,
so Lemma~\ref{lem:escape} applies. The weight is $kN$ throughout.
\end{proof}

\section{Eliminating cancellation from the construction}

We next arrange $p\nmid g$. The forward character must vanish in
all tagged sums whereas its inverse must survive in $V$. The
following lemma treats both requirements on the same selector.

\newpage
\begin{lemma}\label{lem:trace}
Let $p\ge5$ be prime and $r=c/a$ as above. Suppose
$h=\ord_p(r)\ge4$ and $e=v_p(r^h-1)\ge1$. Put
\[
 \nu=e,\qquad d=h\nu,\qquad q=p^d,\qquad N=(q-1)/(p^\nu-1).
\]
There is a primitive selector of length $N$ with
\begin{align}
 &\sum_{i<N}b_i r^{-i}\not\equiv0\pmod p,\label{eq:inverse}\\
 &\sum_{i<N}b_i r^i\equiv\sum_{i<N}b_i b_{i+t}r^i
       \equiv0\pmod{p^e}\quad\text{for every }t.\label{eq:forward}
\end{align}
\end{lemma}

\begin{proof}
Since $h\mid p-1$, we have $h\mid N$ and $p\nmid N$. Let
$J=(q-1)/(p-1)$ and $\alpha=(p-1)/h$. Choose a generator $\theta$
of $\F_q^*$ with $\theta^{\alpha J}=r\bmod p$. Starting with any
generator, its $(q-1)/h$ power generates the group of order $h$.
The desired change of exponent is a unit modulo $h$ and can be
chosen prime to $q-1$ by imposing residue 1 at the primes of $q-1$
not dividing $h$. Set
\[
 b_i=\ind_{\Tr_{\F_q/\F_{p^\nu}}(\theta^i)\ne0}.
\]
The trace is a nonzero linear form, since the trace of 1 is $h$.
The projective count of Lemma~\ref{lem:singer} over the field of
size $p^\nu$ gives least period $N$ and weight $p^{\nu(h-1)}$.

\smallskip
\noindent\emph{The inverse character.}
Use the integer polynomial
\[
 P(X)=\prod_{l=0}^{\nu-1}
    \left(\sum_{j=0}^{h-1} X^{p^{l+\nu j}}\right)^{p-1}.
\]
In the field, $P(x)=\Tr(x)^{p^\nu-1}$, so $P(\theta^i)=b_i$.
Each exponent occurring in $P$ is a multiple of $p^\nu-1$, by
reducing $p^{l+\nu j}$ modulo $p^\nu-1$ and summing over $l$.
Its base-$p$ digits are the selection counts in the brackets. They
sum to $\nu(p-1)$ without carries, giving exponents in $(0,q-1)$.
Only the exponent $\alpha J$ survives summation against $r^{-i}$.
Indeed all ratios are $N$th roots, and only this exponent gives 1.
It has constant digit $\alpha$. Its coefficient
\[
 \left(\frac{(p-1)!}{(\alpha!)^h}\right)^\nu
\]
is a unit modulo $p$, as is the factor $N$. This proves
\eqref{eq:inverse}.

\smallskip
\noindent\emph{Lifting the indicator.}
Lift the minimal polynomial of $\theta$ to a monic polynomial $f$
over $\Z/p^e\Z$. The ring
$\mathcal R=(\Z/p^e\Z)[X]/(f)$ contains the base ring faithfully,
is free over it, and reduces to $\F_q$. An element nonzero modulo
$p$ is a unit by a finite geometric series. Lift $\theta$ uniquely
to $\xi$ with $\xi^{q-1}=1$ by successive corrections modulo
$p^j$, using the unit derivative. Uniqueness gives
$\xi^{\alpha J}=r$ in $\mathcal R$ because $r^h=1$ there. We have
\[
 P(\xi^i)^{p^{e-1}}=b_i\quad\text{in }\mathcal R.
\]
For residue zero this follows from $p^{e-1}\ge e$. For residue one
each $p$th power increases the precision by at least one.

\smallskip
\noindent\emph{The forward characters.}
Expand one or two lifted indicators, writing $u=1,2$ for their
number. A translation contributes only a factor independent of $i$
in each monomial. Each bracket has exponent $B=(p-1)p^{e-1}$.
If its selection counts are $m_j$, the coefficient valuation is
\[
 v_p\left(\frac{B!}{\prod_j m_j!}\right)
   =\frac{\sum_j s_p(m_j)-(p-1)}{p-1},
\]
where $s_p$ denotes the sum of base-$p$ digits. This follows by
counting multiples of $p^j$ in a factorial. A term that survives
modulo $p^e$ has \emph{total} coefficient valuation at most $e-1$
across all $u\nu$ brackets. If its dependence on $i$ is $\xi^{iE}$,
then
\[
 s_p(E\bmod(q-1))\le (u\nu+e-1)(p-1).
\]
Indeed, shifting the digits of the counts, folding their positions
modulo $d$, and carrying around the circle can only decrease their
total. Each carry reduces it by $p-1$, and a final row of digits
all equal to $p-1$ represents zero.

Again $p^\nu-1$ divides $E$, since each copy contributes
$B\sum_{l<\nu}p^l$ modulo that integer. Thus $(r\xi^E)^N=1$.
For the ratio to be 1 modulo $p$ we need $E\equiv-\alpha J\bmod(q-1)$.
That residue has digit sum $(h-1)\nu(p-1)$, strictly exceeding
$(2\nu+e-1)(p-1)$ because $h\ge4$ and $\nu=e$.
Every remaining ratio differs from 1 by a unit. Its geometric sum
is zero in $\mathcal R$, proving \eqref{eq:forward}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:one}]
Use any pair of adjacent-interchange blocks with the parameters
of Lemma~\ref{lem:trace}. We have $v_p(D)=e$ since $h\mid N$ and
$p\nmid N$. Both geometric sums vanish modulo $p^e$, since
$r-1$ is a unit and $r^N=1$ there. By \eqref{eq:block} and
\eqref{eq:inverse}, $V$ is a unit modulo $p$. Thus $p\nmid g$.
Lemma~\ref{lem:transfer} and \eqref{eq:forward} remove the entire
$p^e$ from $Q_1$.

For $p=5$ take $k=1$. For $e=1$ start with $m=4$. For $e=2$
start with $m=2$, where $2^{4m}-3^4=175$. Both choices give order
4 modulo 5. To attain higher valuations, suppose
$2^{4m}\equiv3^4\bmod 5^j$ with $j\ge2$. Replace $m$ by
$m+4t5^{j-1}$ for $0\le t<5$. Since $v_5(2^{16}-1)=1$, the
multiplier $2^{16\cdot5^{j-1}}$ differs from 1 by a unit times $5^j$.
Exactly one choice gains another digit. Follow that choice up to
the desired precision, then choose a lift that gains no more.
Throughout these lifts $m\equiv2\bmod5$ and $m\bmod4$ is fixed.
Thus $5\nmid mN$ and $5\nmid K=N$.

For the general assertion, take $k=p-1$ and $m\equiv1\bmod(p-1)$
large enough when $p\ne7$. The order of $r$ modulo $p$ is that
of 2, which is at least 4 since $p\ge5$ and $p\ne7$.
For $p=7$ use $k=1$ and $m$ a positive multiple of 6, giving
order 6. Multiplying both $k,m$ by $p^j$ preserves the order
and increases $v_p(r^h-1)$ by $j$. In all cases, after fixing the
valuation $e$, increase $m$ by multiples of $p^e(p-1)$.
This preserves $r$ modulo $p^{e+1}$, so the selector stays fixed.
Lemma~\ref{lem:escape} gives the asserted growth.
\end{proof}

\section{Checks and scope}

The following finite examples use $B=Q/Q_0$ and $M=Q/Q_1$.
The first is the published control in \cite{FC}. The other two
use the trace construction over $\F_5$ and $\F_{25}$, respectively.
For each entry we compute the exact total and test all $n$ tag
positions modulo $B$.
\[
\begin{array}{rrrrrr}
\toprule
 n&K&g&B&M&\lfloor\log_2 Q_1\rfloor+1\\
\midrule
465&155&6505&5&5&451\\
624&156&1&5&5&622\\
32552&16276&1&25&25&32548\\
\bottomrule
\end{array}
\]
For the last two rows take $\theta$ to be the residue class of $X$
modulo $X^4-X^3-2X^2-2$ and $X^8-2X^7-2X^6-3$, respectively.
The blocks are $(1000,0100)$ and $(10,01)$ in selector order.
The script verifies that successive powers traverse all nonzero
vectors, then uses absolute trace power sums and the nondegenerate
trace pairing to test the relative trace. Reversing the selector
in the second row removes 5 from $Q$ itself.

For a simultaneous example take $k=12,m=48$, with primes 5 and 7.
Both valuations of $2^{48}-3^{12}$ are 1. Dimension 3 works for
each selector, giving lengths 155 and 399, hence $N=61845$ and
$n=2968560$. The selector moments and correlations verify
Lemma~\ref{lem:transfer} modulo 35. A separate computation of $F_0$
gives $v_5(g)=v_7(g)=1$, so the missed part is divisible by 35.
Here $2^{48}-3^{12}>N^2$. Independently, the script evaluates
$F_0$ modulo $35^2$ backwards from the bits and propagates $F_i/35$
modulo 35. The latter sequence is a unit multiple of $F_i/g$ modulo
35. Splitting the two actual arrays into columns by position modulo
48 and taking cyclic correlations checks all $2968560$ shifts.
We do not need the exact missed part.

The supplementary script \texttt{verify.py} also compares the formulas with
literal rotation sums on all primitive classes through length 15
having positive weight and $D>0$. As a control, reversing the selector
of the length 624 word and using blocks $(10,01)$ gives a word of
length 312 with $v_5(Q)=2$, $B=25$ and $M=5$. Here one power of 5
is still visible. These checks are independent of the proofs. Our constructions rule out any test that relies on
exposing at least one of a prescribed finite set of denominator
primes, even on cycles containing them all. Whether all denominator
primes can be missed on one nonintegral primitive cycle remains open
in this work.

\subsection*{Contributions and verification}
MoZiling8 selected the research direction, posed the questions and
requested verification, a prior-art search and an English manuscript.
OpenAI Codex (GPT-6) developed the arguments and examples, wrote and ran
the checks, reviewed related work and drafted the manuscript. The work
is primarily AI-generated. The same AI system carried out the internal
audit using a separate implementation. No independent human verification,
formal verification or peer review is claimed.

\end{document}